\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Recovering Identities from Generation Length}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Recovering Multilinear Identities from Generation Length},
  pdfsubject={Finite tests and exponential rates for classes of multilinear algebras},
  pdfkeywords={Algebra length, multilinear identities, Specht modules, matrix rank, generation}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Span}{span}

\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\T}{\mathcal T}
\newcommand{\X}{\mathcal X}
\newcommand{\C}{\mathcal C}
\newcommand{\E}{\mathcal E}
\newcommand{\Sym}{\mathfrak S}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\lo}{\underline{\sigma}_1}
\newcommand{\hi}{\overline{\sigma}_1}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\begin{document}
\title{\textbf{Recovering Multilinear Identities\\ from Generation Length}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We ask which multilinear identities of a class of finite-dimensional
algebras can be inferred from the lengths needed to generate its
members. We impose a finite list of additional identities as a test
and measure an extremal length in the resulting class. With the original
operations, heights determine exactly the images of the identity
spaces in the semisimple heads of the word modules.
In every positive characteristic, distinct classes can agree even
on all attainable lengths at every dimension bound and generating
dimension under every such test. Adding one symmetric binary
operation makes full recovery possible over every field. For a
first difference in degree \(d\), the worst-case separating length
with one generator is of order \(d\log d\). The required dimension
can nevertheless be exponential in \(d\). We also construct one
test per dual line with a uniform gap between exponential growth
rates. Over a finite field a single rate comparison detects a
specified nonidentity. Over an algebraically closed field, a
decision by a disjunction of positive rate comparisons can
require as many tests as there are field elements.
\end{abstract}
\noindent\textbf{Keywords:} Length of algebras, multilinear identities,
inverse problems, context matrices, exponential growth.

\noindent\textbf{2020 Mathematics Subject Classification:} 17A01, 17A30, 08B05, 20C30.

\section{What can generation length tell us?}

Suppose all products of three elements vanish, with either
bracketing. Can a length measurement reveal whether the product
is commutative? Compare the class defined by the two zero
laws with its commutative subclass. An algebra generated by \(x\) with \(x^2=z\ne0\)
already attains the largest possible length, two, on both sides.
In characteristic two even imposing arbitrary extra multilinear
identities in the same product cannot distinguish the two classes
by their maximal lengths. Yet a single extra symmetric product
\(\beta\) allows us to compare \(x\beta(x,x)\) with
\(\beta(x,x)x\) using just one generator. This example will also
give a test separating linear from exponential growth.

\subsection{Observations}
Fix a field \(K\) and a finite set \(\Omega\) of multilinear
operations, of arities between \(2\) and a fixed \(r\ge2\).
A word is an ordered rooted tree with operations at its internal
vertices. Its degree counts the leaves, including repetitions.
There are no constants, unary operations or supplied unit.
Write \(P_d\) for the space with basis all degree-\(d\) words
using the names \(x_1,\ldots,x_d\) once each. We consider classes
\(\V\) of all finite-dimensional \(K\)-algebras satisfying a fixed,
possibly infinite, list of identities \(f=0\), \(f\in P_d\), \(d\ge2\).
Write \(I_\V(d)\subseteq P_d\) for all their multilinear identities
of degree \(d\), and \(I^\perp\) for a subspace annihilator.
The symmetric group \(\Sym_d\) acts on words by relabelling.
Write \(\PP(E)\) for the lines of a vector space \(E\) over \(K\).

For a generating subspace \(S\) of a nonzero algebra \(A\),
let \(L(A,S)\) be the least \(n\) for which the values of words
of degrees at most \(n\) on \(S\) span \(A\).
The excess is \(b(A,S)=\dim A-\dim S\). Put
\[
 \Lambda_\V(N,k)=
 \max_{\substack{A\in\V,\ \dim A\le N\\ \dim S=k}}L(A,S),
 \qquad M_\V(B)=\max_{\substack{A\in\V\\b(A,S)\le B}}L(A,S),
 \qquad H(\V)=\sup_{B\ge0} M_\V(B).
\]
All maxima range over generating pairs. The parameter \(k\)
is the dimension of the chosen generating space and need not
be the least number of generators of the algebra. Here \(1\le k\le N\)
and \(B\ge0\) are integers. Zero-product spaces are always available.
The height \(H\) may be infinite. We will justify the maxima below.

A \emph{test} is an identity class \(\T\). It is finite if it can
be defined by finitely many such identities. Its height is a
separate issue. An observation of \(\V\) is made on
\(\V\cap\T\). In the enlarged signature we write \(\V^\beta\)
for the class defined by the old identities and
\(\beta(x,y)=\beta(y,x)\) alone. Thus a test on \(\V^\beta\)
can relate this new product to the old operations. We call the algebra obtained by forgetting \(\beta\) the
\emph{old reduct}. No associativity is imposed on \(\beta\).

For any class \(\X\), use the following rates, with all logarithms
to base two.
\[
 \sigma(\X)=\lim_{B\to\infty}\frac{\log M_\X(B)}{B},\quad
 \lo(\X)=\liminf_{N\to\infty}\frac{\log\Lambda_\X(N,1)}{N},\quad
 \hi(\X)=\limsup_{N\to\infty}\frac{\log\Lambda_\X(N,1)}{N}.
\]
The first limit exists. We use both one-generator rates to avoid
assuming that they coincide.

\subsection{The reconstruction theorem}
\begin{theorem}\label{thm:main}
For every field the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item In the original signature let \(\overline{I_\V(d)}\) be the
image of \(I_\V(d)\) in the head
\(P_d/(\rad K[\Sym_d])P_d\), where \(\rad\) denotes the
Jacobson radical. Then
\[
\begin{aligned}
 & H(\V\cap\T)\le H(\W\cap\T)\quad\text{for every finite test }\T\\
 &\qquad\Longleftrightarrow\qquad
 \overline{I_\W(d)}\subseteq\overline{I_\V(d)}
                              \quad\text{for every }d\ge2.
\end{aligned}
\]
In positive characteristic even the collection of all
tested \(\Lambda(N,k)\) can fail to determine the class.
\item Fix any one of the statistics
\(H,\ \sigma,\ \lo,\ \hi\), denoted by \(F\).
Then
\[
 \V\subseteq\W\quad\Longleftrightarrow\quad
 F(\V^\beta\cap\T)\le F(\W^\beta\cap\T)
                    \quad\text{for every finite test }\T .
\]
For height, tests of finite height suffice, and one may instead
compare all \(\Lambda(N,1)\) for such tests.
\item For each \(d\ge2\) with \(P_d\ne0\) there are
\(a>b\ge0\) depending only on \(d,\Omega\). Each line
\([\ell]\in\PP(P_d^*)\) gives a finite test \(\T_\ell\),
independent of \(\V\). Writing \(\X=\V^\beta\cap\T_\ell\), we have
\begin{equation}\label{eq:gap}
 \ell\in I_\V(d)^\perp\ \Longrightarrow\ \lo(\X)\ge a,
 \qquad
 \ell\notin I_\V(d)^\perp\ \Longrightarrow\ \sigma(\X)\le b .
\end{equation}
\end{enumerate}
\end{theorem}

To recover \(I_\V(d)\), keep a line when the observed rate
is at least \((a+b)/2\). Since \(\lo\le\hi\le\sigma\), any
one of the three rates selects exactly the lines in \(I_\V(d)^\perp\).
Intersect their kernels to recover \(I_\V(d)\), taking an empty
intersection to be \(P_d\). This uses one bit per line. Over an infinite field
even one degree may require infinitely many tests in the protocol
of Section~\ref{sec:card}. We do not assume that the observed
asymptotic rates can be computed from a finite presentation.

Section~\ref{sec:height} proves the height assertion and the
counterexamples. Section~\ref{sec:context} characterizes fixed
budgets. Section~\ref{sec:marker} proves the sharp order
\(d\log d\) for one-generator detection. The rate construction
in Section~\ref{sec:rates} uses long strings of the new product
to turn the loss of one input into a strict rate gap. Sections
\ref{sec:sets} and~\ref{sec:card} treat simultaneous tests for
sets of lines and the cost of detecting one nonidentity.

\subsection{Related work}
Guterman and Kudryavtsev studied characteristic sequences and
length bounds for nonassociative algebras \cite{GK20,GK22}.
The rank formula for a tree series
and its minimal representation is classical \cite{BL,KMW},
as is the construction of syntactic algebras by contexts
\cite{FS}. Related rank bounds occur in arithmetic circuit
complexity \cite{FLOS}. In the learning problem for
multiplicity tree automata one has access to queries about a
series \cite{MW}. Here we receive only extremal lengths or
growth comparisons after imposing identities. The unknown object
is a class of algebras. Its generation rate differs from the
rate of growth of multilinear codimensions studied, for example,
in \cite{GSZ}.

Our starting points are the exact-length rank criterion of
\cite{Li1} and the existence of minimal subclasses at a prescribed
positive rate \cite{Li2}. We recall the proofs in the forms
needed here. The inverse problem requires an additional step.
We must make a particular direction in the dual detectable from
extremal lengths, although the observer cannot choose a model,
a generating space or an evaluation inside it.

\section{Heights in the original signature}\label{sec:height}

\subsection{Grading and finite truncation}
Let \(U_i\) be the span of the words of degree at most \(i\)
on \(S\), with \(U_0=0\). The associated graded algebra
\(G=\bigoplus_{i\ge1} G_i\), where \(G_i=U_i/U_{i-1}\),
inherits all operations by adding degrees. Lowering any one
input index lowers the target index, and all terms of an
identity have the same total degree on homogeneous inputs.
Thus all identities pass to \(G\). The space \(G_1=S\)
generates it. Its length is the largest occupied degree and
both dimension budgets are unchanged.

Above degree one each occupied degree is a sum of at most \(r\)
smaller occupied degrees. There are at most \(b(A,S)\) of these
new degrees. Thus \(L(A,S)\le r^{b(A,S)}\), proving existence
of the maxima. Along a path in a nonzero word on degree-one
inputs, the internal vertices have distinct degrees above one.
Their number is at most the excess.

A one-hole context is a word with one specified leaf replaced
by a hole. In the free algebra, impose a list of identities by taking
their substitutions by words in all one-hole contexts, including
the hole alone, and taking the linear span. This is the ideal of
consequences. Multilinearity expands arbitrary substitutions and
side inputs into words. Each resulting relation is homogeneous in
the occurrence count of every letter. No polarization is needed,
even over a finite field. A nonzero residue in degree \(d\)
on finitely many letters is witnessed by the quotient truncated
above \(d\). This finite-dimensional algebra satisfies the list.
Consequently, even though we only use finite-dimensional models,
\begin{equation}\label{eq:sum}
 I_{\V\cap\T}(d)=I_\V(d)+I_\T(d),\qquad
 H(\V)=\sup\{d\ge1:I_\V(d)\ne P_d\},
\end{equation}
where \(I_\V(1)=0\). For the first equality the ideal generated
by the two lists is the sum of their ideals. Taking the
multidegree \((1,\ldots,1)\) component commutes with this sum.
For the second equality a nonzero top word witnesses its
degree in the free truncation. In the other direction take a top
word in the length grading and give its leaves distinct names.

The symmetric group \(\Sym_d\) acts on \(P_d\) by relabelling.
For \(d\ge2\) and a submodule \(J\le P_d\), write \(\T(d,J)\) for the test
imposing a basis of \(J\) and killing every word of degrees
\(d+1,\ldots,d+r-1\) on distinct names. All higher words vanish.
To see this, repeatedly replace a vertex with leaf children by a
new leaf until the number of leaves first enters this window.
Each step removes at most \(r-1\) leaves, and reversing the
steps is substitution. At degree \(d\) only renamings contribute
to the multilinear part of the ideal. Hence \(I_{\T(d,J)}(d)=J\)
and
\begin{equation}\label{eq:height}
 H(\V\cap\T(d,J))=d\quad\Longleftrightarrow\quad I_\V(d)+J\ne P_d .
\end{equation}

\subsection{Exactly what the heights see}
Set \(R=K[\Sym_d]\), with Jacobson radical \(\rad R\).
The head \(P_d/(\rad R)P_d\) is the largest semisimple
quotient of the unrestricted word module. Denote the image
of \(I\le P_d\) in this quotient by \(\overline I\).
We use the standard facts that \((\rad R)P_d\) is the
intersection of the maximal submodules and that \(R\)
is semisimple if the characteristic does not divide \(d!\)
\cite{ASS,Webb}.

\begin{proof}[Proof of Theorem~\ref{thm:main}\textup{(i)}, height comparison]
Suppose \(\overline{I_\W(d)}\subseteq\overline{I_\V(d)}\)
for every \(d\). If \(I_\V(d)+I_\T(d)\) is proper, it lies
in a maximal submodule, which contains \((\rad R)P_d\).
This maximal submodule therefore contains \(I_\W(d)+I_\T(d)\) as well.
Equation~\eqref{eq:sum} gives \(H(\V\cap\T)\le H(\W\cap\T)\)
for every test, even an infinite list.

Conversely if the containment fails, project the semisimple
head modulo \(\overline{I_\V(d)}\) onto a simple summand where
the image of \(\overline{I_\W(d)}\) is nonzero. The kernel \(J\)
of the composite map from \(P_d\) contains \(I_\V(d)\) and satisfies
\(J+I_\W(d)=P_d\). The finite test in~\eqref{eq:height} gives
height \(d\) on the first side and at most \(d-1\) on the second.
\end{proof}

The equality case is related to the \(\beta^*\)-equivalence of
submodules in \cite{Goldie}. In a finite-dimensional module \(M\)
a submodule is small (its sum with any proper submodule stays
proper) precisely when it is contained in every maximal submodule.
Thus \(X,Y\le M\) have equal images in the head precisely when
\((X+Y)/X\) and \((X+Y)/Y\) are small in \(M/X\) and \(M/Y\),
respectively. Indeed these conditions say that \(X\) and \(Y\)
lie in exactly the same maximal submodules. The role of
\eqref{eq:height} is to realize the comparison by finite identity
tests in each degree.

In characteristic zero the height criterion recovers the entire multilinear
theory, and in characteristic \(p\) it recovers all degrees
below \(p\). The next result exhibits an obstruction at degree
\(p\) that persists when both dimension budgets are recorded.

\begin{theorem}[Indistinguishable lengths in every positive characteristic]
\label{thm:blind}
Let \(\operatorname{char}K=p>0\) and let \(C_j\) denote the
left-associated product on \(j\) inputs, with \(C_1(x)=x\).
Use a single binary product. Let \(\V\) be defined by
\(x(yz)=0\) and \(C_{p+1}=0\). Define \(\W\) by adding
\[
 s_p=\sum_{\pi\in\Sym_p}C_p(x_{\pi(1)},\ldots,x_{\pi(p)})=0 .
\]
Then \(\W\subsetneq\V\). For every test \(\T\) in this signature
and every \(N\ge k\ge1\), the sets of lengths attainable with
\(\dim A\le N,\ \dim S=k\) coincide in the two intersections.
\end{theorem}
\begin{proof}
In degree \(p\) the first law kills exactly the non-left-comb
monomials and the cutoff has no effect. Thus the remaining
permutations form the regular module and \(s_p\) is nonzero.
If \(s_p\in I_{\V\cap\T}(p)\) the intersections agree.
Otherwise every degree-\(p\) identity of \(\T\) has coefficient
sum zero on the left combs. Indeed summing all relabellings,
modulo the other shapes, would otherwise give a nonzero multiple
of \(s_p\).

Take the ladder with basis \(e_1,\ldots,e_p\), whose only nonzero
basis products are \(e_i e_1=e_{i+1}\) for \(i<p\).
It satisfies the laws of \(\W\). On a basis tuple the only possible
nonzero evaluation of a summand of \(s_p\) uses \(p\) copies
of \(e_1\), and the scalar \(p!\) vanishes in \(K\).
It satisfies \(\T\) as well. If a test identity failed at basis
inputs \(e_{i_1},\ldots,e_{i_j}\), its result would be
\(c e_m\), with \(c\ne0\) and \(m=\sum i_\nu\le p\).
Replace the inputs by left combs of these degrees on disjoint
fresh names and append \(p-m\) fresh right inputs successively.
This degree-\(p\) test consequence takes the value \(ce_p\)
on \(e_1,\ldots,e_1\). Its coefficient sum on the left combs
is \(c\), a contradiction.

Any length below \(p\) on the first side passes to the grading,
where \(s_p\) vanishes for degree reasons. Length \(p\) requires
excess at least \(p-1\), since the surviving left comb has
successive degrees \(2,\ldots,p\). At that budget the ladder
with \(k-1\) extra zero-product generators realizes \(p\)
on the second side. Larger lengths are excluded on both sides.
\end{proof}

At \(p=2\) the added identity is commutativity. The theorem concerns
the upper bound \(\dim A\le N\), with generating dimension exactly
\(k\). It completes the counterexample in Theorem~\ref{thm:main}.

\section{Exact dimension budgets}\label{sec:context}
For a fixed budget the question is which parts of the dual space
can be realized at that cost. We give the criterion before
introducing any additional operation.

\subsection{The support of a functional}
Let \(Q(k)_j\) be the degree-\(j\) word space on \(k\) letters
\(u_1,\ldots,u_k\), with repetitions allowed and no imposed laws.
For \(0\ne f\in Q(k)_d^*\), extend \(f\) by zero in all other
degrees. Define
\[
 r_i(f)=\rank\big(f(C[w])\big)_{w,C},\qquad
 E_f=\Span\big\{g\mapsto f(g(u_{j_1},\ldots,u_{j_d})):
                         1\le j_1,\ldots,j_d\le k\big\}\subseteq P_d^* .
\]
Here \(w\) runs over words of degree \(i\) and \(C\) over trees
with one hole and \(d-i\) ordinary leaves labelled by the \(u_j\).
We include the hole by itself. The subspace \(E_f\) is invariant
under the dual action of \(\Sym_d\) and nonzero since the
substitutions span \(Q(k)_d\). We call it the support of \(f\)
in the multilinear dual.

We restate the rank criterion of \cite{Li1} using a functional
on the unrestricted word space. This separates the rank cost,
which depends on \(f\) alone, from admissibility in the unknown
class, which depends only on \(E_f\).

\begin{lemma}[Exact length]\label{lem:support}
A pair in \(\V\) of length exactly \(d\ge2\) with
\(\dim S=k\) and \(b(A,S)\le B\) exists if and only if some
\(0\ne f\in Q(k)_d^*\) satisfies
\begin{equation}\label{eq:feas}
       \sum_{i=2}^d r_i(f)\le B,\qquad E_f\subseteq I_\V(d)^\perp .
\end{equation}
\end{lemma}
\begin{proof}
In the length grading choose a nonzero functional on \(G_d\)
and pull it back along evaluation at a basis of \(G_1\). Each
context matrix factors through \(G_i\), and all the indicated
substitutions of identities vanish.

Conversely, in the free algebra \(Q(k)\) take the quotient by
\[
               J_f=\{v:f(C[v])=0\text{ for all contexts }C\}.
\]
Composition of contexts shows that this is an ideal. It is graded
since a given context tests at most one degree. The quotient has
degree-\(i\) dimension \(r_i(f)\) up to degree \(d\), top dimension
one and no higher degrees. This is the context quotient of
\cite{Li1}, taken here before imposing any identities.

For any defining identity of \(\V\), substitute arbitrary words
and place the result in any context. Only degree \(d\) can
contribute to \(f\). In that degree replace each input occurrence
in the substituted words and side inputs by its own fresh name,
using the same replacement in every term. The result belongs to
\(I_\V(d)\). Identifying the names again gives precisely a
substitution covered by \(E_f\). Thus the value of each identity
lies in \(J_f\). Add \(k-r_1(f)\) independent zero-product
directions to the generating space and the algebra if necessary.
This leaves the excess and length unchanged.
\end{proof}

\subsection{A list independent of the unknown class}
Let \(\E(d,k,B)\) consist of the inclusion-minimal \(E_f\) satisfying
the rank bound in~\eqref{eq:feas}, without its identity condition.
Every feasible support contains such a minimal one, by finite
dimension. The list may be empty or infinite.

\begin{theorem}[Fixed budgets]\label{thm:budget}
At fixed \(k,B\), the inequalities
\[
  \Lambda_{\V\cap\T}(k+B,k)\le\Lambda_{\W\cap\T}(k+B,k)
                  \quad\text{for all tests }\T
\]
are equivalent to the following implications for \(2\le d\le r^B\)
and \(E\in\E(d,k,B)\).
\[
             E\subseteq I_\V(d)^\perp
               \quad\Longrightarrow\quad E\subseteq I_\W(d)^\perp .
\]
It suffices to use the finite tests \(\T(d,E^\perp)\).
\end{theorem}
\begin{proof}
Given a minimal support \(E\) on the left, the corresponding test realizes
length \(d\) on the first side by Lemma~\ref{lem:support} and
\eqref{eq:sum}. As the test cuts off higher degrees, the comparison
forces length \(d\) on the second side too. Its support lies in
\(E\cap I_\W(d)^\perp\) and equals \(E\) by minimality.

Conversely, if the first maximum is \(d>1\), a witness supplies a
support containing a minimal one inside \(I_\V(d)^\perp\cap I_\T(d)^\perp\).
The implication and the lemma give length \(d\) on the second
side. For \(d=1\) the comparison is automatic.
\end{proof}

Over a finite field one may enumerate the nonzero coefficient
vectors and compute the ranks and minimal supports by elimination.
For \(k=1\), substitution of a single letter for every name maps
\(P_d\) onto the coinvariants \(P_d/\Span\{v-\pi v\}\), identified
with \(Q(1)_d\) by the tree shapes. Each support is a line in the
dual of this quotient. Every such line occurs at some finite
budget and is automatically minimal. Thus comparisons at one
generator over all budgets and all tests see exactly reverse inclusion of the
images of the identity spaces in the coinvariants.

There is a different way to recover the lost information if one
can measure a dimension instead of a length. For
\(g\in I_\W(d)\setminus I_\V(d)\), take
\(\T=\T(d,I_\V(d))\) and use \(d\) generators. The degree-\(d\)
piece of the free truncation for \(\V\) on \(d\) letters attains
the largest possible \(\dim G_d\) in \(\V\cap\T\).
Every length grading from \(\W\cap\T\) on \(d\) generators
receives a surjection from this piece in degree \(d\).
Indeed the raw degree-\(d\) relations of the first truncation are
spanned by identifications of names in \(I_\V(d)\), by the
fresh-name argument above. The second grading also kills the
nonzero residue of \(g\). Its dimension in degree \(d\) is
strictly smaller. Thus these single graded dimensions, with
unrestricted total budget, already reflect inclusion.

\section{Finite detection with one symmetric product}\label{sec:marker}

\subsection{A common algebra for a dual line}
For \(d\ge2\) let \(U\) be one plus the number of raw words
on \(d\) letters using each at most once and using a nonempty
\emph{proper} subset. In particular, when there is just one
binary operation and \(d=2\), we have \(U=3\).

\begin{lemma}\label{lem:copy}
For \(0\ne\ell\in P_d^*\) there is an algebra \(A(\ell)\)
of dimension at most \(U\) generated by \(a_1,\ldots,a_d\)
and graded by nonempty subsets of \([d]=\{1,\ldots,d\}\).
Its singleton components are \(Ka_j\), and its full component
is a line \(Kc\) with
\[
               m(a_1,\ldots,a_d)=\ell(m)c \quad(m\in P_d).
\]
An operation takes disjoint supports to their union and vanishes
on overlapping supports. If \(\ell\in I_\V(d)^\perp\), then
\(A(\ell)\in\V\).
\end{lemma}
\begin{proof}
On the raw free algebra on \(d\) letters use the context quotient
from Lemma~\ref{lem:support}, with the functional equal to
\(\ell\) in multidegree \((1,\ldots,1)\) and zero elsewhere.
Each context now tests at most one multidegree. Repeated-letter
words vanish, and the full component is the quotient by
\(\ker\ell\). Every singleton survives since a nonzero full word
uses every letter. The only substitutions that contribute to
\(E_f\) are permutations, so \(E_f=\Span(\Sym_d\ell)\).
Invariance of \(I_\V(d)\) gives the last assertion, without padding.
\end{proof}

\subsection{Encoding different inputs}
\begin{theorem}\label{thm:finite}
For each \(d\ge2\) with \(P_d\ne0\), there is an integer
\(D\le d(3+2\lceil\log d\rceil)\) such that for each
\([\ell]\in\PP(P_d^*)\) a finite test \(\T_\ell^{\rm fin}\)
of height \(D\) satisfies the following equivalences. With
\(\X=\V^\beta\cap\T_\ell^{\rm fin}\),
\[
  \ell\in I_\V(d)^\perp
  \quad\Longleftrightarrow\quad \Lambda_\X(U+2d,1)=D
  \quad\Longleftrightarrow\quad H(\X)=D.
\]
The defining identities of the test have degree at most \(D+r-1\).
\end{theorem}
\begin{proof}
Fix a representative \(\ell\) and work first without a choice of \(\V\).
We encode the letters of \(A(\ell)\) by unordered binary trees
for \(\beta\). Start with \(b_\varnothing=\beta(x,\beta(x,x))\).
For a binary string \(w\), set
\[
         b_{w0}=\beta(b_w,x),\qquad
         b_{w1}=\beta(b_w,\beta(x,x)).
\]
The continuing subtree has at least three leaves, so its partner
determines the last bit even at an unordered vertex. Select the lexicographically first \(d\)
different strings of length \(s=\lceil\log d\rceil\) and write
\(t_i\le3+2s\) for the corresponding leaf counts. No selected
tree is a proper subtree of another. All their proper subtrees
are the leaf, the two-leaf tree, or prefix trees with fewer
than \(s\) bits. There are at most \(2+2^s-1\le2d\) of them.

Adjoin one basis vector for each distinct proper subtree. Keep
the original operations on \(A(\ell)\) and set them to zero
when an input belongs to the added space. On two subtree vectors
let \(\beta\) return their unordered graft if it is a proper
subtree, and return \(a_i\) if it is the \(i\)-th selected tree.
All remaining entries are zero. This table is symmetric. Its
old reduct is \(A(\ell)\) with a zero-product summand.
The leaf \(x\) generates the whole algebra. Give each subtree its leaf degree and give the
component of support \(J\) in \(A(\ell)\) degree \(\sum_{i\in J}t_i\).
The resulting grading has degree-one space \(Kx\) and highest
degree \(D=\sum_i t_i\).

For each \(g\in P_d\), decorate its \(i\)-th variable with the
\(i\)-th selected tree, giving all \(D\) leaves distinct names
consistently across terms. The resulting polynomial
\(\widetilde g\) takes the value \(\ell(g)c\) on \(D\) copies of
\(x\). Evaluation on these copies defines an invariant functional
\(\lambda\) on the enlarged multilinear space of degree \(D\),
identifying \(c\) with one. It is nonzero since \(\ell\ne0\).
Every element of \(\ker\lambda\) vanishes identically in the
constructed algebra. On homogeneous inputs a degree above one
forces the result above \(D\), and all degree-one inputs are
multiples of \(x\).

Take \(\T_\ell^{\rm fin}\) to be \(\T(D,\ker\lambda)\) with
symmetry imposed. The construction witnesses its height \(D\),
independently of \(\V\). When \(\ell\in I_\V(d)^\perp\), the
witness also belongs to \(\V^\beta\) by Lemma~\ref{lem:copy}.
Otherwise choose \(g\in I_\V(d)\) with \(\ell(g)=1\).
Then \(\widetilde g\) is an identity of \(\V^\beta\) and,
together with \(\ker\lambda\), spans the whole top space.
Thus \(H(\X)\le D-1\).
\end{proof}

This proves the finite assertions of Theorem~\ref{thm:main}(ii).
Indeed, failure of inclusion produces \(g\in I_\W(d)\setminus I_\V(d)\).
Choose \(\ell\) killing \(I_\V(d)\) with \(\ell(g)=1\).
The same test separates both heights and one-generator maxima.
Inclusion gives all comparisons by monotonicity.

\begin{example}[A shortest separation in characteristic two]\label{ex:three}
For the two classes of Theorem~\ref{thm:blind} at \(p=2\),
take a graded basis \(x,y,z\) in degrees \(1,2,3\), set
\(\beta(x,x)=y\) and \(xy=z\), and set all other entries to zero.
Here \(x_1\beta(x_2,x_3)-\beta(x_2,x_3)x_1\) detects \(z\)
on the diagonal. The top-kernel test separates at length three.
A one-generator grading of length at most two is automatically
commutative in its old product, so length three is minimal.
\end{example}

\subsection{A matching obstruction}
\begin{theorem}\label{thm:cost}
Fix any finite enlargement of a single binary product by operations
of arity at least two. Over every field and for every \(d\ge2\)
there are classes \(\W_d\subsetneq\V_d\) first differing in degree
\(d\) with the following property. Under any common test in the
enlargement, a strict difference in maximal length at budgets
\(N,k\) requires the larger length to be at least
\[
            c\,d\max\{1,\log d/\log(k+1)\},
\]
where \(c>0\) depends only on the enlarged signature.
\end{theorem}
\begin{proof}
Truncate the free binary theory above \(d\) to obtain \(\V_d\).
For \(\W_d\) add the single identity
\[
       A_d=\sum_{\pi\in\Sym_d}\operatorname{sgn}(\pi)
                    C_d(x_{\pi(1)},\ldots,x_{\pi(d)})=0 .
\]
The distinct monomials show that \(A_d\) survives in \(\V_d\).
No relation has been added below degree \(d\). On any repeated
pair of inputs the terms cancel in pairs, including in
characteristic two.

Take a maximizing pair on the larger side and pass to its length
grading. If \(A_d\) vanished there, the smaller side would realize
the same length. Thus some evaluation on a homogeneous basis is
nonzero, using \(d\) distinct basis vectors.
For a constant \(C\ge2\) depending only on the signature, at most
\((Ck)^h\) basis vectors have degree at most \(h\), \(h\ge1\).
Indeed they are spanned by words of that size, and a tree on
\(j\) leaves has fewer than \(2j\) vertices. Prefix notation on
a fixed alphabet encodes its shape, followed by \(j\) letter choices.

The output degree is at least \(d\) and at least
\((h+1)(d-(Ck)^h)\). When \(d\ge2Ck\), take
\(h=\lfloor\log_{Ck}(d/2)\rfloor\). This gives at least
\((d/2)\log_{Ck}(d/2)\). When \(d<2Ck\), the ratio
\(\log d/\log(k+1)\) is bounded in terms of \(C\).
Reducing \(c\) proves the claim.
\end{proof}

At \(k=1\) the worst-case detecting length is therefore of order
\(d\log d\). This order concerns word length. The dimension
needed to witness a distinction can be much larger.

\subsection{Length and dimension are different costs}
\begin{proposition}\label{prop:dimension}
In the single binary signature, for each \(d\ge2\) there are
classes \(\W\subsetneq\V\) first differing in degree \(d\)
for which every \(A\in\V\setminus\W\) satisfies
\[
   \dim A\ge \operatorname{Cat}_{\lfloor d/2\rfloor-1},
   \qquad \operatorname{Cat}_j=\frac{1}{j+1}\binom{2j}{j}.
\]
This lower bound applies to the old reduct of any witness to
a strict length comparison after a common test in any enlargement.
\end{proposition}
\begin{proof}
Put \(n=\lfloor d/2\rfloor\) and \(m=\operatorname{Cat}_{n-1}\).
There are \(m\) ordered binary shapes \(u_i\) on \(n\) leaves
by the Catalan recurrence at the root. Choose \(m\) distinct
shapes \(v_j\) on \(d-n\) leaves. Define a functional \(\ell\)
on \(P_d\) by assigning \(\delta_{ij}\) to every labelling
of the root product \(u_i v_j\), and zero to the other shapes.
Its kernel is invariant. Set
\(\V=\T(d,\ker\ell)\) and \(\W=\T(d,P_d)\).

For \(A\in\V\setminus\W\) choose an input tuple and a
linear functional \(\varphi\) on \(A\) giving a nonzero scalar
evaluation on \(P_d\). The evaluation kills \(\ker\ell\) and
therefore equals \(c\ell\) for \(c\ne0\). Let \(b_i,b'_j\)
be the values of \(u_i,v_j\) on the first \(n\) and last
\(d-n\) inputs in their given orders. Then
\(\varphi(b_i b'_j)=c\delta_{ij}\), forcing the \(b_i\)
to be linearly independent. A maximizing witness on the larger
side of a strict comparison must have reduct outside \(\W\).
\end{proof}

The bound grows as \(2^d/d^{3/2}\) up to constant factors.
For these particular classes the height test already separates
at length \(d\) with one generator. In the free truncation on
one letter a diagonal shape \(u_i v_i\) survives because
\(\ell\) is invariant under every permutation of the names,
so it factors through the coinvariants. This is a direct
instance of a rank lower bound with rows indexed by trees
and columns by contexts \cite{BL,FLOS}.

\section{From dual functionals to rate gaps}\label{sec:rates}

\subsection{The budget limit}
We record the argument for the excess parameter from \cite{Li1}.
For every class \(\X\),
\begin{equation}\label{eq:inf}
 M_\X(a+b)\le M_\X(a)M_\X(b),\qquad
 \lo(\X)\le\hi(\X)\le\sigma(\X)=
       \inf_{B\ge1}\frac{\log M_\X(B)}{B}.
\end{equation}
Indeed, for a pair of excess at most \(a+b\), take a homogeneous
basis in its length grading. Retain degree one and the first
\(a\) basis vectors above it in nondecreasing order of
degree, or all if fewer. The discarded span is an ideal since
every operation strictly increases the degree of each input.
The quotient has length at most \(M_\X(a)\), so each retained
vector has degree at most this number. In the original grading
use the retained span as a new generating space of excess at
most \(b\). Replacing each new input by words of degree at most
\(M_\X(a)\) proves the product inequality. Dividing \(B\) by
a fixed block size with bounded remainder proves the infimum
formula for the logarithms. Finally
\(\Lambda_\X(N,1)\le M_\X(N-1)\).

\subsection{One test for a set of directions}
The finite-height tests above cannot separate rates, since all
their rates vanish. Instead we use repeated copies of a small
algebra. On the high side each copy multiplies the length by at
least \(d\). On the low side, below the root of the contracted tree,
full branching cannot persist for \(t\) consecutive steps. Long runs of \(\beta\) between
copies make this difference visible per unit of excess.

Fix \(d\ge2\), write \(P=P_d\ne0\) and let \(Z\) be a nonempty set of
\(K\)-lines in \(P^*\). For \(t\ge1\) and \(I\le P\), set
\begin{align*}
 R_t(Z)&=\bigcap_{[\ell]\in Z}\ker(\ell^{\otimes t})\subseteq P^{\otimes t},\\
 J_t(I)&=\sum_{i=1}^t P^{\otimes(i-1)}\otimes I\otimes P^{\otimes(t-i)} .
\end{align*}
Write \(\PP(0)=\varnothing\). With \(U\) as in
Section~\ref{sec:marker}, set \(D_t=d^{t-1}(d-1)\) and
\(H_0=L+d\), where \(L\ge1\) is an integer large enough that
\begin{equation}\label{eq:lt}
  b_t=\frac{\log D_t}{t(L+2)}
       < a_t=\frac{\log d}{L+U}.
\end{equation}
The inequality is equivalent to
\[
       (L+U)\log\!\bigl(d/(d-1)\bigr)>t(U-2)\log d .
\]
In particular \(L=O_{d,\Omega}(t)\) suffices.

\begin{theorem}[A finite rate test]\label{thm:tensor}
There is a finite test \(\T_{Z,t,L}\) of degree at most
\(1+td(r+H_0)\) in the enlarged signature, hence of degree
\(O_{d,\Omega}(t^2)\) for the least admissible \(L\), such that for
\(I=I_\V(d)\) and \(\X=\V^\beta\cap\T_{Z,t,L}\),
\begin{align}
   Z\cap\PP(I^\perp)\ne\varnothing
         &\ \Longrightarrow\ \lo(\X)\ge a_t,\label{eq:high}\\
   R_t(Z)+J_t(I)=P^{\otimes t}
         &\ \Longrightarrow\ \sigma(\X)\le b_t.\label{eq:low}
\end{align}
For one line and \(t=1\), the test uses only symmetry, monomial
zeros and proportionalities of two monomials.
\end{theorem}

The two hypotheses are mutually exclusive since an incident
\(\ell\) supplies a nonzero tensor functional killing both
summands. They need not exhaust all possibilities at a given
\(t\). We first construct the test, then prove each bound.
The degree estimate concerns the longest identity. It places no
polynomial bound on the number of identities.

\subsection{Constructing the test}
Call \(\beta\) the marker and operations in \(\Omega\) old.
We orient a tree from the inputs toward the output when describing
products. A child lies closer to the inputs than its parent.
A run of \(s\) markers is the comb
\[
 B_0(w)=w,\qquad B_{s+1}(w)=\beta(B_s(w),y_{s+1}).
\]
We always use fresh variables for new inputs, including in
different runs. Impose symmetry of \(\beta\) and the following
four rules.
\begin{enumerate}[label=\arabic*.,leftmargin=1.7em]
\item Kill all old-only monomials with \(d+1,\ldots,d+r-1\) leaves.
\item Kill \(\beta\) applied to two basic operation outputs,
including cases in which one or both operations are \(\beta\).
\item Impose \(B_{H_0+1}(x)=0\).
\item Kill each pattern in which an old basic output passes through
\(1,\ldots,L\) markers into a slot of another old operation.
Leave all other slots as variables.
\end{enumerate}

Call \(B_{L+j}(\omega(x_1,\ldots,x_q))\) a \emph{packet of
index \(j\)}, where \(1\le j\le d\) and \(\omega\) is any old
operation of arity \(q\). For every old degree-\(d\) monomial \(m\)
and every choice of packets \(p_1,\ldots,p_d\) with a repeated
index impose
\begin{equation}\label{eq:repeat}
              \beta(m(p_1,\ldots,p_d),y)=0 .
\end{equation}

For the remaining patterns label slots by packet index.
Fix \(j_i\in[d]\) for \(2\le i\le t\). Form a chain from
\(m_1,\ldots,m_t\in P\), starting at the bottom, by
\begin{align*}
 Q_1&=m_1(p_{1,1},\ldots,p_{1,d}),\\
 Q_i&=m_i(w_{i,1},\ldots,w_{i,d}),\qquad
 w_{i,j}=
 \begin{cases}
 B_{L+j}(Q_{i-1}) & j=j_i,\\
 p_{i,j} & j\ne j_i .
 \end{cases}
\end{align*}
Here \(p_{i,j}\) is a fresh packet of index \(j\).
The assignment
\[
    m_1\otimes\cdots\otimes m_t\longmapsto\beta(Q_t,y)
\]
is linear on the tensor product. For every choice of links and
packet operations, set its value on a basis of \(R_t(Z)\) equal
to zero. These are multilinear identities since every slot,
including a linked input, occurs exactly once per term with
the same leaf names. A packet adds at most \(r+H_0\) leaves
and a link adds at most \(H_0\), proving the degree bound.
The list is finite even when \(Z\) is infinite. For \(t=1\)
and a singleton \(Z=\{[\ell]\}\), normalize at a monomial
\(m_0\) with \(\ell(m_0)=1\) and use the differences
\(m-\ell(m)m_0\) for \(m\ne m_0\).

\subsection{A single generator gives the higher rate}
\begin{proof}[Proof of \eqref{eq:high}]
Take an incident \([\ell]\), normalize as above and use \(h\)
copies of \(A(\ell)\) from Lemma~\ref{lem:copy}, with letters
\(a_{i,j}\) and full vectors \(c_i\). Add \(z,v\) and vectors
\(u_{i,s}\) for \(i<h,\ 1\le s\le L\). The old reduct is the
direct sum of the copies and a zero-product space, hence belongs
to \(\V\). Write an arrow \(w\to w'\) for the two symmetric
entries \(\beta(w,z)=\beta(z,w)=w'\). The full table is
\[
\begin{aligned}
 &z\to v\to a_{1,1},\qquad
 a_{i,1}\to a_{i,2}\to\cdots\to a_{i,d}\quad(1\le i\le h),\\
 &c_i\to u_{i,1}\to\cdots\to u_{i,L}\to a_{i+1,1}
                                   \quad(1\le i<h),
\end{aligned}
\]
with all other basis entries zero in bases respecting supports.

Any old word with more than \(d\) inputs vanishes since the
supports of its inputs would have to be disjoint within one
copy. This verifies the first rule. No product
has a \(z\)-component, which gives the second rule. After one
marker the only possible continuation is with a \(z\)-component
on the side. The longest runs have at most
\(\max\{d+1,L+d\}=H_0\) steps. An old product has support
size at least two in each contributing copy, so only its
full component can enter a nonzero run. It takes at least
\(L+1\) steps to return to an old input. This proves the
third and fourth rules.

Packet \(j\) takes values in the span of the \(a_{i,j}\)
with \(2\le i\le h\). For an old word to survive, all its
packet contributions must lie in the same copy, with distinct
indices. This proves~\eqref{eq:repeat}. With indices ordered,
the coefficient of \(c_i\) is the product of the packet
coefficients in that copy times \(\ell(m)\).
A link of index \(j\) sends \(c_i\) to a scalar multiple of
\(a_{i+1,j}\) for \(i<h\), and kills \(c_h\). The scalar depends
only on the side inputs. The same calculation at the next vertex
therefore contributes another factor \(\ell(m)\). By induction
we get, for arbitrary inputs,
\[
       \beta(Q_t,y)=\ell(m_1)\cdots\ell(m_t)\,v_0
\]
for a vector \(v_0\) independent of the \(m_i\), allowing zero
when a run ends. Thus the last identities hold as well.

The vector \(z\) gives all first-copy letters, and \(m_0\)
on each copy gives \(c_i\), so \(z\) generates everything.
Give \(z,v,a_{1,j}\) degrees \(1,2,2+j\), respectively.
Give each support the sum of its letter degrees. With \(s_i\)
the degree of \(c_i\), give \(u_{i,s}\) degree \(s_i+s\)
and \(a_{i+1,j}\) degree \(s_i+L+j\). This is a grading with
\begin{equation}\label{eq:rec}
            s_1\ge d,\qquad s_{i+1}=ds_i+dL+d(d+1)/2 .
\end{equation}
Hence the length is at least \(d^h\) in dimension at most
\(2+h(U+L)\). Taking \(h=\lfloor(N-2)/(U+L)\rfloor\)
for all sufficiently large \(N\) gives the lower limit.
\end{proof}

\subsection{Loss of branching gives the lower rate}
\begin{proof}[Proof of \eqref{eq:low}]
The chain map vanishes identically on \(J_t(I)\) by substitution
of the old identities into a chain. It vanishes on \(R_t(Z)\)
by the test. The sum hypothesis thus kills every chain with
its outgoing marker.

Take a nonzero word in the top degree of a length grading
of excess at most \(B\), evaluated on generators. Every
subword has nonzero value. Combine adjacent old vertices
into maximal connected components. Each component has at
most \(d\) boundary inputs, including both leaves and attached
marker runs. Otherwise the cutoff argument of
Section~\ref{sec:height} kills it. By rules 2 and 3, markers
occur in combs of length at most \(H_0\), after interchanging
children if needed. Rule 4 forces a run between two components
to have length \(L+j\), \(1\le j\le d\).

Contract the components to vertices and the intervening runs
to edges. If any components exist, this produces a rooted tree
with at most \(d\) children per vertex. On any path there cannot be \(t\)
successive nonroot vertices each having \(d\) children.
Indeed, all boundary inputs at such a vertex come from children.
Cutting just below the top old operation of each child gives
packets. The first outgoing marker exists since the vertex
is not the root. Repeated indices would violate~\eqref{eq:repeat}.
For distinct indices rename the slots by index, which simply
chooses another monomial in \(P\). Along the proposed path
keep each connecting child intact and make the cuts only
off the path and at the bottom. The result, including the
first marker above the top vertex of the path segment, is a
substitution into a vanishing chain. This is a contradiction.

We need a quantitative consequence of this prohibition. Put
one unit of mass at a nonroot vertex. For \(t\) steps divide
the mass at each vertex equally among its children, discarding
it at leaves. Every path of \(t\) steps passes through at least
one parent with at most \(d-1\) children. Thus every descendant
at distance \(t\) receives at least \(1/D_t\), and there are
at most \(D_t\) such descendants.

Each edge of a contracted path accounts for at least \(L+1\)
markers and the top old operation of its child. These are
disjoint sets of internal vertices on one path of the original
tree. Their degrees are distinct and greater than one, so the
contracted path has at most \(B/(L+2)\) edges. At depth \(1+qt+s\), \(0\le s<t\),
the vertex count is at most \(d^{1+s}D_t^q\).
The whole tree thus has at most
\[
               1+d^t(B+1)D_t^{B/(t(L+2))}
\]
vertices. Each accounts for at most \(d-1\) old operations
and at most \(d\) incoming runs of length at most \(H_0\).
There is at most one extra run above the root. A word with no
old operations has at most \(H_0+1\) leaves. Counting at most
\(r-1\) extra leaves per operation gives
\[
                  M_\X(B)\le C(B+1)2^{b_t B}
\]
for \(C\) independent of \(B\) and the generating dimension.
This also covers \(D_t=1\), when only the linear prefactor
remains. This proves the upper bound and completes
Theorem~\ref{thm:tensor}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:main}]
For a singleton \(Z=\{[\ell]\}\), take \(t=1\).
If \(\ell\) does not annihilate \(I\), then \(\ker\ell+I=P\).
This proves~\eqref{eq:gap} with \(a=a_1,b=b_1\).
If \(\V\not\subseteq\W\), choose
\(g\in I_\W(d)\setminus I_\V(d)\) and
\(\ell\in I_\V(d)^\perp\) with \(\ell(g)=1\).
By~\eqref{eq:inf} the same test reverses all three proposed
rate comparisons strictly. The converse follows by monotonicity.
\end{proof}

\subsection{The two products in characteristic two}
Return to Example~\ref{ex:three}. Take \(d=2,\ U=3,\ t=L=1\)
and \(\ell(xy)=1,\ \ell(yx)=0\). Then \(H_0=3\) and the test
has degree at most eleven. The two rates satisfy
\[
   \lo(\V^\beta\cap\T_\ell)\ge\tfrac14,\qquad
   \sigma(\W^\beta\cap\T_\ell)=0.
\]
In the first class each copy has basis \(a_{i,1},a_{i,2},c_i\)
and only \(a_{i,1}a_{i,2}=c_i\) is nonzero in the old table.
Equation~\eqref{eq:rec} starts at \(s_1=7\) and gives
\(s_{i+1}=2s_i+5\). Thus the construction has dimension \(4h+1\)
and length \(12\cdot 2^{h-1}-5\).

On the commutative side the upper proof gives \(M(B)=O(B+1)\).
For a matching example list the basis as
\(z,c_1,u_1,a_2,c_2,u_2,a_3,\ldots\) and truncate at any
dimension \(N\). Keep just the symmetric entries
\[
 zz=c_1,\qquad \beta(c_i,z)=u_i,\qquad
 \beta(u_i,z)=a_{i+1},\qquad a_{i+1}z=c_{i+1}
\]
whose outputs remain. Old triple products vanish, and a run
from an old output takes exactly two steps to reach an old
input when that input exists. Neither product outputs \(z\).
Packets of index two vanish, and packets of index one have
zero products with each other. These facts check the rules
and the last identities. The basis positions give the degrees
and \(z\) generates the list, so the length is \(N\).
In particular the lower rate can coexist with unbounded length.

\subsection{Sharpness of the upper rate for a single line}
The estimate on the low side of~\eqref{eq:low} is attained
for \(t=1\) whenever \(d\ge3\), \(P_d\ne0\) and the old
signature includes a \((d-1)\)-ary operation \(\mu\).
Take \(\V=\T(d,P_d)\) and any dual line. Then \(I_\V(d)=P_d\).
Write \(\X=\V^\beta\cap\T_\ell\) for the resulting class.
For \(h\ge1\) take basis vectors \(a_i,c_i\) for \(1\le i\le h\)
and \(u_{i,s}\) for \(i<h,\ 1\le s\le L\). Set \(x=a_1\).
The only nonzero entries are
\[
  \mu(a_i,\ldots,a_i)=c_i,\qquad
  c_i\to u_{i,1}\to\cdots\to u_{i,L}\to a_{i+1}\quad(i<h),
\]
where the first entry holds also for \(i=h\) and each arrow
means symmetric multiplication by \(x\) under \(\beta\).
Every composite of two old operations vanishes, hence all
old degree-\(d\) words vanish even on packet inputs.
No operation outputs \(x\), each run has length at most
\(L+1\), and its first \(L\) steps from an old output give
vectors unusable by \(\mu\). All rules hold.

Starting from \(\deg x=1\), set \(\deg c_i=(d-1)\deg a_i\)
and increase the degree by one along each arrow. The generator
\(x\) realizes length at least \((d-1)^h\) in dimension
\(h(L+2)-L\). Taking \(h=\lfloor(N+L)/(L+2)\rfloor\) gives
\[
        \lo(\X)=\hi(\X)=\sigma(\X)=\frac{\log(d-1)}{L+2}.
\]
For instance, with one binary product and \(d=3\) we have
\(U=10\), and \(L=12\) gives \(b_1=1/14<a_1=\log(3)/22\).

\subsection{Recovery by classes of small positive rate}
Call a class \(\C\) critical if \(\sigma(\C)>0\) and every
proper identity subclass has strictly smaller rate.
Here is a consequence of the rate gap and the intersection
method of \cite{Li2}.

\begin{corollary}\label{cor:critical}
For \(d\ge2\) and every \(\varepsilon>0\), an old polynomial \(g\in P_d\)
is an identity of \(\V\) if and only if it holds on the old
reducts of all critical \(\C\subseteq\V^\beta\) with
\(0<\sigma(\C)<\varepsilon\).
\end{corollary}
\begin{proof}
If \(g\) fails, choose \(\ell\) annihilating \(I_\V(d)\)
with \(\ell(g)=1\). In the singleton test take \(L\) so large
that~\eqref{eq:lt} holds and \(\log d/(L+2)<\varepsilon\).
Counting the same contracted trees with the unrestricted
branching bound \(d\) gives
\(a_1\le\sigma(\X)\le\log d/(L+2)\) for
\(\X=\V^\beta\cap\T_\ell\).

There is a minimal identity subclass of \(\X\) of this rate.
Indeed, at any fixed \(B\) the identity spaces in degrees
through \(r^B\) of the intersection of a nonempty descending
chain agree simultaneously with those of one member. They
are the increasing unions by the finite substitution argument
of Section~\ref{sec:height} and stabilize by finite dimension.
Lemma~\ref{lem:support} thus gives the infimum of the chain's
\(M(B)\) at the intersection. Taking infima in~\eqref{eq:inf}
shows the same for rates. Zorn's lemma now gives the desired
minimal class \(\C\), which is critical. If \(g\) held there,
the low bound applied to \(\V\) with \(g=0\) added would give
\(\sigma(\C)\le b_1<a_1\). The forward direction is immediate.
\end{proof}

\section{When one test covers many lines}\label{sec:sets}

Theorem~\ref{thm:tensor} reduces the issue to a question about
forms on the dual space. We say that degree \(t\) separates \(Z\)
if for every subspace \(I\le P\)
\begin{equation}\label{eq:span}
 Z\cap\PP(I^\perp)=\varnothing
      \quad\Longrightarrow\quad R_t(Z)+J_t(I)=P^{\otimes t}.
\end{equation}
Testing all subspaces here is convenient even though actual
identity spaces are invariant under relabelling.

\begin{proposition}\label{prop:sep}
A projective linear subspace is separated in degree one.
A set of \(s\ge1\) lines is separated in degree \(s\).
Over an algebraically closed field every nonempty projective
closed set is separated in some finite degree.
\end{proposition}
\begin{proof}
For \(Z=\PP(D)\) the condition is \(D^\perp+I=P\), by duality.
For lines represented by \(\ell_1,\ldots,\ell_s\) missing
\(\PP(I^\perp)\), choose \(v_i\in I\) with \(\ell_i(v_i)=1\).
Replace each factor \(x_i\) of a pure tensor by
\(x_i-\ell_i(x_i)v_i\). This does not change its residue
modulo \(J_s(I)\), and the result is killed by every
\(\ell_i^{\otimes s}\).

For the last claim first work over any field. Identify
\(S=\operatorname{Sym}(P)\) with the ring of formal polynomials
on \(P^*\), and use the homogeneous vanishing ideal
\[
   \mathfrak a(Z)=\bigoplus_{j\ge0}
    \{F\in S_j:F(\ell)=0\text{ for all }[\ell]\in Z\}.
\]
Write \(\mathfrak a=\mathfrak a(Z)\). Multiplication
from \(P^{\otimes t}\) onto \(S_t\) takes \(R_t(Z)\) onto
\(\mathfrak a_t\) and \(J_t(I)\) onto the degree-\(t\) part
of the ideal \((I)\). Its kernel lies in \(R_t(Z)\). Hence
the spanning condition is equivalent to
\[
                   (\mathfrak a+(I))_t=S_t .
\]
This uses no division by a factorial. Now suppose \(K\)
is algebraically closed and \(Z\) is projective closed.
If \(Z\) and \(\PP(I^\perp)\) are disjoint, the affine
common zero set is just the origin. By the
Nullstellensatz \cite[Ch.~I]{Hartshorne}, some power of
each coordinate lies in the sum, which gives the equality
for all sufficiently large \(t\) at this \(I\).

For fixed \(\dim I\), the locus of equality is open in the
Grassmannian. In a local basis for \(I\), use the maximal
minors of the matrix whose columns are a basis of
\(\mathfrak a_t\) and all products of basis elements of
\(I\) with degree-\((t-1)\) monomials. The opens increase
with \(t\) by multiplication and stabilize by Noetherianity.
Taking the maximum over dimensions gives a single \(t\).
\end{proof}

For instance, over \(\F_5\) let \(P\) have basis \(x,y\)
and take the two lines with coordinates \((1,2),(1,3)\).
They satisfy \(X^2+Y^2=0\). The tensor relations in degree
two are spanned by \(x\otimes y-y\otimes x\) and
\(x\otimes x+y\otimes y\). In a binary signature with
\(x,y\) denoting the two orderings of the product, we have
\(d=t=2,\ D_t=2,\ U=3\). Already \(L=1\) gives
\(b_t=1/6<a_t=1/4\).

\subsection{One polynomial over a finite field}
For \(0\ne g\in P\) put \(Z_g=\{[\ell]:\ell(g)\ne0\}\).
Then \(g\notin I\) if and only if
\(Z_g\cap\PP(I^\perp)\ne\varnothing\).
Over \(\F_q\) the set \(Z_g\) has \(q^{n-1}\) points, \(n=\dim P\).
The following calculation exploits the fact that identities
hold under every relabelling of their inputs.

\begin{theorem}\label{thm:finitefield}
Over \(K=\F_q\) put \(G_g=K[\Sym_d]g\), \(m=\dim G_g\).
The least positive \(t\) for which \eqref{eq:span} holds for
\(Z_g\) is given by
\[
\begin{array}{ll}
  (n-1)(q-1)+1 & \text{if \(I\) ranges over all subspaces of \(P\)},\\
  (n-m)(q-1)+1 & \text{if \(I\) ranges over the spaces \(I_\V(d)\)}.
\end{array}
\]
With the second value of \(t\) a single finite test detects
\(g\notin I_\V(d)\) by comparison of any of \(\lo,\hi,\sigma\)
with \((a_t+b_t)/2\).
\end{theorem}

\begin{proof}
In both problems disjointness is equivalent to \(g\in I\).
The smallest such \(I\) is \(A=Kg\) in the first problem,
and \(A=G_g\) in the second. Indeed, every identity space is
invariant, and \(\T(d,G_g)\) realizes \(G_g\). Since \(J_t(I)\)
increases with \(I\), it suffices to compute the first degree
where \((\mathfrak a(Z_g)+(A))_t=S_t\).

Choose a basis \(g,x_1,\ldots,x_{n-1}\) of \(P\) whose first
\(e=\dim A\) members span \(A\). Normalizing \(\ell(g)=1\)
identifies \(Z_g\) with the full affine grid \(\F_q^{n-1}\).
We use its standard homogeneous ideal
\cite[Prop.~2.5]{LRV}, recalling the argument for clarity.
It is generated by
\[
           x_i^q-x_i g^{q-1},\qquad 1\le i\le n-1 .
\]
These forms vanish on the grid. In a fixed degree reduce
\(x_i^q\) to \(x_i g^{q-1}\) until each \(x_i\)-exponent
is below \(q\). Distinct reduced monomials remain distinct on
setting \(g=1\). A polynomial of degree below \(q\) in each
variable vanishing on the grid is zero by successive univariate
interpolation \cite{Ghorpade}. Thus the reduced form of any
homogeneous relation is zero, proving generation.

Setting the first \(e\) basis elements to zero now gives
\[
 S/(\mathfrak a(Z_g)+(A))\simeq
 \F_q[x_e,\ldots,x_{n-1}]/(x_e^q,\ldots,x_{n-1}^q).
\]
The largest nonzero degree is \((n-e)(q-1)\), attained by
the product of the \((q-1)\)-st powers of the remaining variables.
For \(e=n\) this is the empty product of degree zero.
This proves both formulas. The last assertion follows from
Theorem~\ref{thm:tensor}.
\end{proof}

For example, if \(g=xy\) for a single binary product, then
\(n=m=2\), so length one of the tensor chain suffices even
though the unrestricted formula gives \(q\). For \(g=xy-yx\)
we have \(m=1\) in every characteristic and both formulas
give \(q\). The minimality concerns the tensor spanning
criterion for this particular \(Z_g\). It gives no lower bound
on the number of equations or on the degrees in other tests.

\section{How many positive rate observations are needed?}\label{sec:card}

Fix \(d\ge2\) and \(g\ne0\) in \(P=P_d\). We now specify the decision rule.
Each observation chooses a finite enlargement by multilinear
operations of arity at least two, a fixed test \(\T\) there,
and a real number \(u>0\). Write \(\widehat\V\) for the
unrestricted expansion of \(\V\) to that signature. The
observation accepts if
\[
                         \sigma(\widehat\V\cap\T)\ge u .
\]
An \emph{existential family} accepts if at least one member
accepts. All choices are fixed independently of the unknown
class. We allow even infinite lists of test identities for
the lower bound. In the upper bound one symmetric operation
suffices, with its symmetry included in the test.

\begin{theorem}\label{thm:card}
Let \(K\) be algebraically closed and suppose there are
at least two ordered operation trees with \(d\) leaves
before the leaves are named. For every \(0\ne g\in P_d\)
the minimum size of an existential family detecting
\(g\notin I_\V(d)\) is \(|K|\). The lower bound already
holds on finitely based old classes of height at most \(d\).
\end{theorem}

The upper bound holds over any infinite field. Use the
singleton tests of Theorem~\ref{thm:main} with a common
threshold for all lines in \(Z_g\). The lower bound needs
two ingredients. First we vary the identity space along
an affine line. Then we show that each individual test
can accept only finitely many parameters on this line.

The shape assumption cannot simply be discarded. With one
binary product, \(d=2\) and \(g=xy\), relabellings of \(g\)
span \(P_d\). Over any field, \(g\notin I_\V(d)\) is then
equivalent to \(I_\V(d)\ne P_d\). Taking
\(Z=\PP(P_d^*)\), \(t=1\) in Proposition~\ref{prop:sep}
gives a single test even over an algebraically closed field.

\subsection{Moving a relation in a regular module}
\begin{lemma}\label{lem:deform}
Let \(R\) be a finite-dimensional unital associative
\(K\)-algebra, \(m\ge2\) and \(0\ne g\in R^m\).
There are left submodules \(U_s\subseteq R^m\) for
\(s\in K\) with bases depending affinely on \(s\), of fixed
dimension, such that \(g\in U_s\) exactly when \(s=0\).
\end{lemma}
\begin{proof}
Reorder the coordinates so \(g=(a,b,\ldots)\) with
\(a\ne0\). The left ideal \(J=Ra\) has a simple quotient
\(f:J\to D\), and \(f(a)\ne0\) since \(a\) generates \(J\).
If \(b\) acts singularly on \(D\), take \(0\ne v\) in its
kernel and put \(c=0\). Otherwise take \(v\) satisfying
\(bv=f(a)\) and put \(c=1\). Then \(q:R\to D,\ y\mapsto yv\)
is onto by simplicity and \(q(b)=cf(a)\). Set
\[
 U_s=\{(x,y)\in J\oplus R:q(y)=(c+s)f(x)\}\oplus R^{m-2}.
\]
These are submodules with the required membership property.
For a \(K\)-linear section \(\eta\) of \(q\), use
\((x,(c+s)\eta f(x))\) on a basis of \(J\), a basis
of \(0\oplus\ker q\), and fixed bases in the remaining
coordinates.
\end{proof}

Apply the lemma with \(R=K[\Sym_d]\). Each ordered operation
tree contributes one regular summand of \(P_d\), so the
hypothesis gives \(P_d\simeq R^m\) with \(m\ge2\).
Take \(\V_s=\T(d,U_s)\). Its degree-\(d\) identities are
exactly \(U_s\). For a concrete example with a single binary
product and \(d=3\), one may use the law
\((xy)z=s\,x(yz)\) together with truncation above degree
three. The polynomial \((xy)z\) then vanishes identically
only at \(s=0\).

\subsection{Closedness at fixed excess}
\begin{lemma}\label{lem:closed}
Let \(K\) be algebraically closed and
\(\X_s=\widehat{\V_s}\cap\T\) for any fixed enlargement
and test. For each integer \(B\ge0\) and real \(w\),
\[
                   \{s\in K:M_{\X_s}(B)\ge w\}
\]
is Zariski closed in the affine line.
\end{lemma}
\begin{proof}
Assume \(w>1\). Let \(r'\) bound all arities in the
enlargement. It suffices to consider lengths
\(w\le j\le(r')^B\) and generating dimensions \(k\le j\).
Indeed a top word in a length grading uses at most \(j\)
basis generators. Their generated graded subalgebra has
the same length and no larger excess, as its part above
degree one is a subspace of the old one.

Fix \(j,k\). Use Lemma~\ref{lem:support} in the enlarged
signature, with \([f]\in\PP(Q(k)_j^*)\), ignoring empty
spaces. The rank sum is the rank of a block diagonal matrix
of context matrices. Its upper bound is closed by minors.
To express the other condition of~\eqref{eq:feas}, substitute
raw words in the defining equations of \(\X_s\) and insert
these in all contexts of total degree \(j\) on the \(k\)
letters. Impose that \(f\) kill each resulting vector.
The fresh-name argument of Lemma~\ref{lem:support} gives
the equivalence. These equations are homogeneous linear in
\(f\) with polynomial coefficients in \(s\) by
Lemma~\ref{lem:deform}. This avoids any choice of a varying
basis for the space of consequences. An arbitrary intersection
of these closed conditions remains closed.

Projection from the product with a projective space is closed
\cite[Ch.~II, Thm.~4.9]{Hartshorne}. Algebraic closedness
ensures that a nonempty fiber over a \(K\)-point has a
\(K\)-point. The projected locus for \(j,k\) is therefore
closed. Taking the finite union proves the lemma.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:card}]
Each member of a correct family rejects \(s=0\).
By~\eqref{eq:inf} it has some \(B\ge1\) for which
\(M_{\X_0}(B)<2^{uB}\). Every parameter it accepts lies
in the closed set \(M_{\X_s}(B)\ge2^{uB}\). This set
misses zero and is finite, since a proper closed subset
of the affine line is finite. The family must cover all
of \(K\setminus\{0\}\), requiring at least \(|K|\) members.
\end{proof}

The lower bound concerns disjunctions of positive thresholds
for the excess rate. It does not apply to arbitrary Boolean
combinations, adaptive choices or one-generator rates. In
particular the complement of a finite accepted set can contain
almost every parameter.

\clearpage
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\pdfbookmark[1]{References}{bibliography}
\renewcommand{\bibfont}{\small}
\setlength{\bibsep}{2.5pt}


\begin{thebibliography}{99}

\bibitem{ASS}
I. Assem, D. Simson and A. Skowro\'nski,
\emph{Algebras and modules}, in Elements of the Representation Theory
of Associative Algebras, vol.~1, Cambridge University Press, 2006,
1--40. \doi{10.1017/CBO9780511614309.002}.

\bibitem{Goldie}
G. F. Birkenmeier, F. Takil Mutlu, C. Nebiyev, N. Sokmez and A. Tercan,
\emph{Goldie\(^*\)-supplemented modules},
Glasg. Math. J. \textbf{52} (2010), issue A, 41--52.
\doi{10.1017/S0017089510000212}.

\bibitem{BL}
S. Bozapalidis and O. Louscou-Bozapalidou,
\emph{The rank of a formal tree power series},
Theoret. Comput. Sci. \textbf{27} (1983), 211--215.
\doi{10.1016/0304-3975(83)90100-7}.

\bibitem{FLOS}
N. Fijalkow, G. Lagarde, P. Ohlmann and O. Serre,
\emph{Lower bounds for arithmetic circuits via the Hankel matrix},
in \emph{37th International Symposium on Theoretical Aspects of
Computer Science}, LIPIcs \textbf{154} (2020), 24:1--24:16.
\doi{10.4230/LIPIcs.STACS.2020.24}.

\bibitem{FS}
Z. F\"ul\"op and M. Steinby,
\emph{Formal series of general algebras over a field and their syntactic algebras},
in Z. \'Esik and Z. F\"ul\"op (eds.),
\emph{Automata, Formal Languages, and Related Topics},
University of Szeged, 2009, 55--78.
\href{https://www.inf.szte.hu/~fulop/publ/fulste_09.pdf}{Author's copy}.

\bibitem{Ghorpade}
S. R. Ghorpade, \emph{A note on Nullstellensatz over finite fields},
Contemp. Math. \textbf{738} (2019), 23--32.
\doi{10.1090/conm/738/14876}.

\bibitem{GSZ}
A. Giambruno, I. Shestakov and M. Zaicev,
\emph{Finite-dimensional non-associative algebras and codimension growth},
Adv. Appl. Math. \textbf{47} (2011), 125--139.
\doi{10.1016/j.aam.2010.04.007}.

\bibitem{GK20}
A. E. Guterman and D. K. Kudryavtsev,
\emph{Upper bounds for the length of non-associative algebras},
J. Algebra \textbf{544} (2020), 483--497.
\doi{10.1016/j.jalgebra.2019.10.030}.

\bibitem{GK22}
A. Guterman and D. Kudryavtsev,
\emph{Algebras of slowly growing length},
Internat. J. Algebra Comput. \textbf{32} (2022), 1307--1325.
\doi{10.1142/S0218196722500564}.

\bibitem{Hartshorne}
R. Hartshorne, \emph{Algebraic Geometry}, Graduate Texts in Mathematics
\textbf{52}, Springer-Verlag, New York, 1977. \doi{10.1007/978-1-4757-3849-0}.

\bibitem{KMW}
S. Kiefer, I. Maru\v{s}i\'c and J. Worrell,
\emph{Minimisation of multiplicity tree automata},
Log. Methods Comput. Sci. \textbf{13} (2017), no.~1, article 16.
\doi{10.23638/LMCS-13(1:16)2017}.

\bibitem{Li1}
Y. Li, \emph{Foundations of Structural Generation: Length Profiles,
Quotient Bounds and Exponential Growth Rates}, preprint, 2026.
\href{https://hexagonmath.org/2612.09237v1}{Hexagon 2612.09237v1}.

\bibitem{Li2}
Y. Li, \emph{Growth Laws and the Existence of Critical Cores in
Algebraic Generation}, preprint, 2026.
\href{https://hexagonmath.org/2612.09241v1}{Hexagon 2612.09241v1}.

\bibitem{LRV}
H. H. L\'opez, C. Renter\'ia-M\'arquez and R. H. Villarreal,
\emph{Affine Cartesian codes},
Des. Codes Cryptogr. \textbf{71} (2014), 5--19.
\doi{10.1007/s10623-012-9714-2}.

\bibitem{MW}
I. Maru\v{s}i\'c and J. Worrell,
\href{https://jmlr.org/papers/volume16/marusic15a/marusic15a.pdf}{%
\emph{Complexity of equivalence and learning for multiplicity tree automata}},
J. Mach. Learn. Res. \textbf{16} (2015), 2465--2500.

\bibitem{Webb}
P. Webb, \emph{A Course in Finite Group Representation Theory},
Cambridge Studies in Advanced Mathematics \textbf{161},
Cambridge University Press, 2016. \doi{10.1017/CBO9781316677216}.

\end{thebibliography}
\end{document}